\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{xcolor,microtype,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{28,45,75}
\definecolor{accent}{RGB}{10,97,105}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
pdftitle={Weak Manin bounds in all dimensions from truncated Vojta},
pdfauthor={Research draft for Ma Yicen}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}

\newcommand{\N}{\mathrm N}
\newcommand{\pp}{\mathfrak p}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dlog}{\mathrm{dlog}\,}
\newcommand{\dd}{\mathrm d}

\newcommand{\Voj}{\textup{(V)}}
\newcommand{\bdeg}{\mathop{\rm deg}\nolimits_*}

\newcommand{\CY}{\textup{(T)}}
\newcommand{\mumin}{\mu_{\min}}
\newcommand{\mumax}{\mu_{\max}}

\newcommand{\Der}{\operatorname{Der}}

\begin{document}
\thispagestyle{empty}
\noindent{\small\color{accent}\textbf{ARITHMETIC GEOMETRY}\hfill
16 DECEMBER 2026}\par
\noindent{\color{accent}\rule{\linewidth}{0.8pt}}
\vspace{4pt}

\noindent{\LARGE\bfseries\color{ink} Weak Manin bounds in all dimensions\\[3pt]
from truncated Vojta\par}
\vspace{6pt}
\noindent{\large A counting version of the height inequality\par}
\vspace{7pt}
\noindent{\small Prepared for Ma Yicen \quad$\cdot$\quad AI-assisted research draft for independent review}
\vspace{5pt}

\begin{abstract}
\noindent We propose a deduction of a counting inequality from the rational-point
case of truncated Vojta in all dimensions. For a smooth projective pair
$(X,D)$ we use the quantity $N_D^{(1)}-h_{K_X+D}$ as a bound on logarithmic
cardinality. The resulting assertion would give $O_\epsilon(B^{1+\epsilon})$
on a fixed dense open of every smooth Fano variety over a number field.
The argument uses the tensor slope identity for adelic vector bundles.
Its main steps are a semipositivity argument for tangent spaces in a limit
of products of places, a bound on tangent subspaces selected after
conditioning, and a descent by congruences with a reference point.
The dimension loss telescopes. Neither a sharp logarithmic factor nor
a leading constant is obtained.
\end{abstract}

\section{Statements and dependencies}

All logarithms are natural. Fix a number field $k$. Use heights relative
to $k$, so $H_k=H_{\rm abs}^{[k:\Q]}$, $h=\log H_k$. Use weight
$\log\N\pp$ per unit of order at a prime ideal, weight one at a real
embedding and two per complex pair. Let $X/k$ be smooth, geometrically
integral and projective, $D$ a reduced simple normal crossings divisor,
possibly empty, and $A$ ample. Write
\[
 \Delta_D(x)=N_D^{(1)}(x)-h_{K_X+D}(x)
 \qquad(x\in (X\setminus D)(k)).
\]
The truncated sum counts a prime of contact with the reduced divisor
once, regardless of its multiplicity or the number of branches met.
Finitely many excluded primes change this sum by $O(1)$.

\begin{theorem}[Proposed counting implication]\label{thm:count}
Assume the two inputs below. For every $\epsilon>0$ there are a proper
closed subset $Z_\epsilon\supseteq D$ and $C_\epsilon>0$, independent
of $R$ and $u$, such that for all $R\ge1$ and $u\in\R$,
\begin{equation}\label{eq:count}
 \#\{x\in(X\setminus Z_\epsilon)(k): h_A(x)\le R,\ \Delta_D(x)\le u\}
       \ \le\ C_\epsilon\exp(u+\epsilon R).
\end{equation}
\end{theorem}

\begin{theorem}[Proposed weak Manin bound]\label{thm:main}
Under the same inputs, let $X$ be smooth, projective, geometrically
integral and geometrically uniruled. Let $L$ be a big and nef
$\Q$-divisor. There is a dense open $U$ independent of $\epsilon$ with
\[
 \#\{x\in U(k):H_L(x)\le B\}\ll_{X,L,k,\epsilon}
 B^{a(X,L)+\epsilon}\qquad(B\ge2).
\]
Here $a(X,L)=\inf\{t>0:K_X+tL\text{ is big}\}$. In particular the
exponent is $1+\epsilon$ for a smooth Fano variety and $L=-K_X$.
\end{theorem}

\paragraph{Diophantine input \Voj.}
For every such pair in every dimension and every $\eta>0$, off a proper
closed subset one has
\begin{equation}\label{eq:vojta}
 h_{K_X+D}(x)\le N_D^{(1)}(x)+\eta h_A(x)+O(1).
\end{equation}
We use this as an explicit input, in the rational-point form of
\cite{OAI}. Only fixed varieties occur in each application. There is
no uniformity assumption on the exceptional subsets or additive constants
across varieties. All auxiliary fields constructed below arise from
sequences of $k$-points. We do not apply \Voj\ to rational points over
transcendental extensions.

\paragraph{Slope input \CY.}
For Hermitian adelic vector bundles on a proper adelic curve with
countable characteristic-zero field we use
\[
 \mumax(E\otimes F)=\mumax(E)+\mumax(F)
\]
from Chen--Yuan \cite[Theorem 1.2]{CY}, together with the standard
Harder--Narasimhan formalism. Only ultrametric places occur in our
application. All the bundles, including the tensor powers, are over
one function field at a time. We check measurability and domination
below. Neither external input is reproved here.

\paragraph{Status and independent checks.}
This is a proposed proof for scrutiny. It has not been independently
verified. Verification of any external formal statement does not verify
the deductions in this paper. Section~\ref{sec:abc} gives a separate
curve proof and an application to Mazur's counting question. The new issues to check are the comparison
of the differential norms under field extension, the jet estimate at
discrete limiting valuations, and the uniformity in the subspace selected
after restricting to a congruence class.

\paragraph{Proof outline.}
A sequence of log height $O(R_i)$ defines a product formula on the field $F$
of its generic tuple. We construct a number $b(F)$ between zero and the
normalized anticanonical height. We then show that every quotient of the
corresponding tangent space has nonnegative degree. To pass to moving
parameters we use many copies over the same field of parameters, retaining
the full product dimension. For point sets of size $\exp(sR_i+o(R_i))$,
write $u_0$ for the relative tangent degree and $n$ for the relative
dimension. One congruence of depth $t$ gives a new set with
\[
 s'\ge s-nt,\qquad u'_0\le u_0-n't,\qquad 1\le n'\le n
\]
as long as the retained exponent is positive. Hence the loss in $s-u_0$
sums to at most $nt$ over all later steps. A positive initial gap would
force a negative relative degree after finitely many steps.

\paragraph{Relation to previous methods.}
Repulsion arguments for rational points include \cite{McK,Tani}.
The use of positive slopes to detect algebraic leaves has a geometric
precedent in \cite{CP}. We give a direct argument with derivations, since
our metrics include a truncated contribution. The elementary direct-sum
identity of arithmetic tensor geometry \cite{ATG} records a sum of point
counts once the summands have been constructed. The tensor operation
needed for the proof below controls slopes of jets. The two statements
serve different purposes.

\section{Sequences, places and differential degrees}\label{sec:mass}

Let $R_i\to\infty$ and let $y_i$ be tuples in a fixed affine space over $k$
with projective log heights $O(R_i)$. Passing to subsequences, for every
polynomial over $k$ its evaluation is eventually zero or eventually nonzero.
The former polynomials constitute a prime ideal. The resulting integral
locus $Y$ has function field $F=k(y)$, where $y$ denotes the generic tuple.
Every fixed nonzero rational function on it evaluates in $k^\times$ eventually.
This is called a generic sequence on $Y$. Its rational points are Zariski
dense even along every infinite subsequence. In characteristic zero the
locus is geometrically integral, since otherwise the points would lie in
the intersections of conjugate components. Every fixed rational construction
has logarithmic height $O(R_i)$ where defined.

\subsection{A limit of the product formula}

For each place $w$ put $a_w(f)=-\log |f(y_i)|_w$ with the above weights
incorporated, and let $c_w=\log\N w$ at finite places and $0$ at infinity.
We specify a profile by the limits of
\begin{equation}\label{eq:profiles}
 R_i^{-1}\sum_w \Phi\big(a_w(f_1),\ldots,a_w(f_l),c_w\big).
\end{equation}
Here $\Phi$ is continuous, positively homogeneous of degree one and
piecewise linear with rational data, bounded in magnitude by a constant
times $\sum |a_w(f_j)|$. We include all such functions and all finite lists
in $F^\times$. Each sum is bounded by elementary height inequalities, and a
diagonal extraction supplies the limits. Projections to subtuples inherit
their profiles. If a new field is built from several tuples, we always
extract once more, keeping the limits already imposed on each projection.

\begin{lemma}[Realization]\label{lem:real}
The profile can be represented by integrating $\Phi(v(f_1),\ldots,v(f_l),c)$
against a finite positive measure. Almost everywhere $v$ is a real valuation
of $F$, trivial on $k$, and $c\ge0$. For $c>0$ its values lie in $c\Z$.
In particular $\int v(f)=0$ for all $f\in F^\times$.
\end{lemma}
\begin{proof}
Enumerate the functions as $f_j$ and choose positive $b_j$ so that
$\sum_w |a_w(f_j)|\le b_j R_i$ whenever the term is defined, enlarging
$b_j$ for finitely many initial indices if necessary. Use a slowly growing
initial segment $j\le J_i$ on which evaluation is defined. Set
\[
 D_{iw}=\sum_{j\le J_i}2^{-j}|a_w(f_j)|/b_j .
\]
Ignore zeros of $D_{iw}$ and put mass $D_{iw}/R_i$ at the coordinates
$(a_w(f_j)/D_{iw})_j$ and $c_w/D_{iw}$, filling missing coordinates by
zero. The product of the intervals $[-2^jb_j,2^jb_j]$ and $[0,\infty]$
is compact metrizable. The total mass is at most one. Take a weak limit.
In its support, up to a null set, $\sum 2^{-j}|v(f_j)|/b_j=1$, by the
uniform integral bound $2^{-J}$ on the tail. The coordinate $c=\infty$
would force all other coordinates to vanish by finite-place discreteness.
For the same reason $v(f)\in c\Z$ if $c>0$.
The valuation identities follow from multiplicativity and the triangle
inequality. The integrated defect of the ultrametric inequality is
$O_k(1/R_i)$ since it occurs only at infinity. Constants have integrated
absolute value tending to zero. Homogeneity gives \eqref{eq:profiles}
by weak convergence. Each indicated test has a continuous extension at
$c=\infty$ on bounded coordinate sets by its finite piecewise linear form.
\end{proof}

We will also mark finitely many distinct moving primes $w=w_i$ with
$c_{w_i}/R_i\to0$. If some fixed $f$ has $|a_{w_i}(f)|\gg R_i$, the
corresponding normalized mass has a positive limit after extraction.
It can be split off before taking the weak limit. Its $c$ is zero. For
each test, this mass contributes exactly the limit of its individual term
divided by $R_i$. Several marked masses may have the same limiting valuation.

\subsection{Norms determined by logarithmic differentials}

At $(v,c)$ write $|f|=\exp(-v(f))$. On $\Omega_F=\Omega^1_{F/k}$ use the
largest ultrametric seminorm for which
\begin{equation}\label{eq:cost}
 \|\dlog f\|\le \exp\big(\min(c,|v(f)|)\big)\qquad(f\in F^\times).
\end{equation}
It is the infimum over expressions as a sum of multiples of these generators
of the maximum of the weighted absolute coefficients. Use completed scalar
extension locally. For a list $\mathcal L$ whose forms span, a determinant
basis $\omega$ and
$\bigwedge_{f\in I}\dlog f=m_I\omega$, its finite-list determinant norm is
\begin{equation}\label{eq:det}
 \log\|\omega\|_{\mathcal L}
   =\min_{\substack{I\subset\mathcal L\\ |I|=\trdeg F,\ m_I\ne0}}
       \left(v(m_I)+\sum_{f\in I}\min(c,|v(f)|)\right).
\end{equation}
Unless a base is specified, transcendence degrees are over $k$. To see the formula,
take the quotient of the weighted sup norm on the free space of generators.
A basis realizing the displayed minimum is orthogonal with those weights,
by the formula for coordinates using maximal minors. Increasing lists give
the full norm by infimum, also on exterior powers. A change of determinant
basis adds a term with zero integral by the product formula. Define
\[
 b(F)=\int\log\|\omega\|,\qquad T_F=\Omega_F^\vee .
\]
For dimension zero put $b(k)=0$. When useful we write $b_{\mathcal L}(F)$
for the integral of the finite-list expression. The notation $b$ is local to this argument
and does not denote the codimension of a face of the effective cone.

\begin{lemma}[Where truncated Vojta enters]\label{lem:b}
Assume \Voj. For any smooth projective model $Y$ of $F$, using the lifted
generic points,
\begin{equation}\label{eq:b}
 0\le b(F)\le \liminf_i h_{-K_Y}(y_i)/R_i.
\end{equation}
In particular the determinant norm is positive almost everywhere and has
integrable logarithm.
\end{lemma}
\begin{proof}
Fix a spanning finite list and resolve the union of its divisors on a
smooth projective model $Y'$ to obtain a reduced normal crossings divisor
$D$. We may further include a divisor supporting the zeros and poles of the
chosen volume form. Each $\dlog f$ extends as a section of
$\Omega^1_{Y'}(\log D)$. Equip the determinant bundle with model metrics
at good primes and fixed metrics elsewhere. At each actual place let
$L_w$ be the log norm of $\omega(y_i)$ as a section of $K_{Y'}+D$.
For each nonzero minor the estimate
\[
 a_w(m_I)+\sum_{f\in I}\min(c_w,|a_w(f)|)\ \ge\ L_w
\]
holds up to bounded errors at a fixed finite set of places. Indeed the
wedge is integral at good primes and bounded at the remaining places.

At a good prime meeting $D$ the right side can be increased by $c_w$.
If any $f\in I$ has nonzero order at the point modulo the prime, its
weight already supplies $c_w$. Otherwise use local normal crossings
coordinates $t_1,\ldots,t_r$ through the reduction, after an unramified
extension if needed. Write $f=u_f\prod t_j^{e_{fj}}$ with $u_f$ a unit.
The integer vectors $(e_{fj})_j$ all annihilate the nonzero vector
$(\ord_w t_j(y_i))_j$, so their rank is at most $r-1$, also after reduction
since all $r$-minors vanish over $\Z$. In a log basis the normal coefficients
of $\dd u_f/u_f$ vanish modulo the prime. The determinant is therefore
divisible by the prime. All model assertions here concern fixed functions
and hold after excluding finitely many primes.

Taking the minimum, summing and dividing by $R_i$ bounds the finite-list
integral below by the lower limit of
\[
 \big(-h_{K_{Y'}+D}(y_i)+N_D^{(1)}(y_i)\big)/R_i.
\]
This is nonnegative by \eqref{eq:vojta}, since every fixed ample height on
$Y'$ is $O(R_i)$ and the sequence eventually avoids each proper closed set.
Take increasing finite lists and apply monotone convergence to the decrease
from the first integrable determinant. This proves the lower bound.

For the upper bound choose a finite cover of $Y$ with regular functions
$g$ whose differentials give local frames of $\Omega_Y^1$. Include the
nonconstant functions in one list. At good primes choose a chart containing
the reduction. The frame $\dd g=g\,\dlog g$ has log cost at most zero
since $a_w(g)\ge0$. At the finitely many other places use compact
subsets of the charts covering the local points, giving bounded errors.
Writing $\omega$ in such frames bounds the finite-list log norm above
by its ordinary log norm for $K_Y$ up to summable constants. This proves
the second inequality. In finite dimension a zero direction after completion
would give zero determinant, which the integral lower bound excludes
almost everywhere.
\end{proof}

\section{Norms in towers of fields}\label{sec:metric}

For a vector space $V$ with the induced norms put
$\bdeg V=-\int\log\|\det V\|$, where a fixed nonzero determinant vector is
understood. Thus $\bdeg T_F=b(F)$. Use subspace and quotient norms.
These degrees are additive in exact sequences endowed with these norms, and
a generically invertible nonexpanding map gives
$\bdeg(\text{source})\le\bdeg(\text{target})$.
These rules follow from the determinant and the product formula. For
ultrametric norms one can use bases orthogonal up to a factor $1+\epsilon$
and then let $\epsilon$ decrease to zero. Such bases follow by successively
lifting a quotient basis to within that factor of its quotient norm.

Here are details of measurability and consistency. Relative to a fixed initial
spanning list the drop of the log determinant in \eqref{eq:det} is
nonnegative and integrable by
Lemma~\ref{lem:b}. For nested norms, the log changes on a subspace and
the corresponding quotient have that same sign and sum to the total change.
Finite-list determinants for these constructions are given by the same
minor operations, also for rational matrices over a larger field. Their
logarithms are tests as in \eqref{eq:profiles}. Thus limits are integrable
and are determined by the joint profile. Equivalently, the error for any
such determinant after truncating to a spanning list is at most the total
remaining determinant change. This also justifies scalar extension and
restriction of the integral to a marginal profile when the data are
defined over that marginal field. For a countable collection of subfields
one can impose the almost-everywhere determinant conclusions simultaneously.

\begin{lemma}[Restriction of the cotangent norm]\label{lem:iso}
For $k\subseteq A\subseteq F$ finitely generated with the induced profiles,
the map $\Omega_A\otimes_A F\to\Omega_F$ is isometric almost everywhere.
Consequently $T_F\to T_A\otimes_A F$ is a metric quotient. If $F/A$ is
finite, $b(F)=b(A)$.
\end{lemma}
\begin{proof}
For $c=0$ the norm is the ordinary non-Archimedean K\"ahler seminorm
$\|\dd f\|\le |f|$. The algebraic extension case follows from
Temkin's isometry theorem \cite[Theorem 5.6.4(i)]{Temkin}, since the
residue characteristic is zero and algebraic extensions are tame.
For clarity, the purely transcendental step has a direct argument.
For $A(t)$ extend the valuation to $\overline A(t)$. Consider any finite
expression of a scalar-extended base differential as $\sum b_i\dd f_i$
and factor the $f_i$ over $\overline A$. Among the finite roots and
poles choose $\alpha$ minimizing $|t-\alpha|$. Extend the base derivation
to a derivation into the scalar-extended base differentials by setting
$\dd t=\dd\alpha$. Then for each such root or pole $\beta$,
\[
 \|\dd(t-\beta)\|=\|\dd(\alpha-\beta)\|
       \le|\alpha-\beta|\le|t-\beta|.
\]
If the list of roots and poles is empty take $\dd t=0$.
The product rule gives the required bound for every $f_i$. The expression
therefore cannot reduce the base norm. In this comparison the base
differentials over $\overline A$ carry their scalar-extended norm by the
algebraic case. Further scalar extension preserves the norm on original
vectors, as one sees using almost orthogonal bases. Taking an infimum and
iterating the two steps proves the assertion for $c=0$.

Suppose $c>0$. Trivial valuations give the trivial norm on a vector space
over the trivially valued field. Otherwise $v(F^\times)=g\Z$ with $g\ge c$.
Choose a uniformizer $\pi$ and lifts $u_1,\ldots,u_d$ of a transcendence
basis of the residue field over $k$. In the completed differential space
the elements
\begin{equation}\label{eq:disc}
 \dlog\pi,\ \dd u_1,\ldots,\dd u_d
 \quad\text{are orthogonal of norms}\quad e^c,1,\ldots,1.
\end{equation}
To verify this, the completion is a Laurent series field in $\pi$ over
a coefficient field containing $k$ and the $u_j$. Indeed one lifts the
separable algebraic residue extension of $k(\bar u_1,\dots,\bar u_d)$
by Hensel's lemma, then expands successively. Differentiation is continuous
since $\|\dd f\|\le e^c|f|$. Differentiating the expansions gives spanning.
For the lower bounds, note that a coefficient
derivation applied to $\dlog f$ has absolute value at most one.
The functional $\pi\partial_\pi$ on $\dlog f$ has absolute value at most
one, and at most $e^{-g}$ on units. Its operator norm is therefore at
most $e^{-c}$. These tests prove the lower estimates for all linear
combinations in \eqref{eq:disc}. Nondegeneracy from Lemma~\ref{lem:b}
allows us to use these completed coordinates without a kernel.

If $v|_A$ is nontrivial, extend a residue transcendence basis for $A$ to
one for $F$ with the same lifts. A uniformizer of $A$ is $u\pi^e$ for a
unit $u$ and a positive integer $e$. Its logarithmic differential is
$e\,\dlog\pi+\dlog u$, with $|e|=1$ and $\|\dlog u\|\le1$.
This preserves the norms in \eqref{eq:disc}. If $v|_A$ is trivial,
a transcendence basis of $A$ itself can be included among the residue
lifts. This proves the lemma in all cases.
\end{proof}

\subsection{Adelic bundles and determinants on subspaces}

For clarity, the field $F$ with the measure of Lemma~\ref{lem:real}
and absolute values $\exp(-v)$ is a proper adelic curve in the sense of
\cite[Section 2]{CY}. The product formula and integrability follow
from \eqref{eq:profiles}. Take the Borel sigma algebra, discard exceptional
null sets and use the indicated completions. The field is countable.
The norms from finite lists are measurable, by the minor formula and its
coordinate version, and their limits are measurable. In a fixed basis
and for a fixed spanning list, the logarithmic comparison with the sup
norm in both directions is bounded by an integrable function, using
the matrices of a fixed basis of generators, all the listed generators
and their weights. To pass to the limit, the drop of the log determinant
bounds the log change in each vector norm. Apply the subspace and
quotient rule to the line it spans. By density the same comparison
holds after completion. The determinant drop is integrable by
Lemma~\ref{lem:b}. This proves domination of the norm and dual norm,
and dual measurability also follows from countability. We thus have
the Hermitian adelic bundles required by \CY.

For future use, for any extension $E/F$ obtained from more tuples and
any $F$-space with our norms, extension of scalars always means the
norm at the restricted valuation followed by normed scalar extension.
Integrated determinants of data defined over $F$ have the same value
in the joint profile. This follows first for finite-list norms by
\eqref{eq:profiles} and then by the determinant bound. Trivial restricted
valuations give zero log cost for determinants defined over $F$.
Almost orthogonal bases give the same subspace and quotient norms
before and after normed scalar extension. For example an adapted basis
chosen within $1+\epsilon$ of the subspace and quotient norms gives
this assertion by letting $\epsilon$ decrease to zero.

\begin{lemma}[Finite approximation on a varying subspace]\label{lem:tail}
Let $S\subset T_F\otimes_F E$ have dimension $d$. Put
$\lambda(S)=\bdeg S$, using the subspace norm, and let $\lambda_l(S)$
use the dual of the $l$th spanning-list cotangent norm.
For any exhaustion by increasing spanning lists,
\begin{equation}\label{eq:tail}
 0\le\lambda_l(S)-\lambda(S)
   \le b_l(F)-b(F)\ \longrightarrow\ 0 .
\end{equation}
Here $b_l=b_{\mathcal L_l}$. The right side is independent of $E$ and
of $S$ as long as the profile of $F$ is fixed.
\end{lemma}
\begin{proof}
The degree of $S$ is the integral of the log determinant of the quotient
$S^\vee$ of $\Omega_F\otimes E$. Its drop is at most the total drop.
In a fixed basis of $S$ its finite-list formula is
\begin{equation}\label{eq:project}
 \lambda_l(S)=\int \min_{I}
  \left(v(m_I(S))+\sum_{f\in I}\min(c,|v(f)|)\right),
\end{equation}
where $I$ runs over $d$ generators restricting to a basis, and $m_I(S)$
is the determinant of their pairings with the chosen basis of $S$.
This proves the stated uniformity by the marginal comparison above.
\end{proof}

\section{Semipositivity of the tangent space}\label{sec:positive}

We use slope $\mu(V)=\bdeg V/\dim V$ for $V\ne0$. The maximal and
minimal slopes are the supremum over nonzero subspaces and the infimum
over nonzero quotients, respectively. We use the filtration and slope
inequality in \cite[Proposition 2.4 and Theorem 2.5]{CY}. In particular,
a nonzero map $U\to V$ of local operator norms at most $e^{h_v}$ gives
$\mumin(U)\le\mumax(V)+\int h_v$. Duality and \CY\ give the additive
identity also for minimal slopes. The tensor norm at an ultrametric
place is the one obtained by using the products of almost orthogonal
bases, with the orthogonality error tending to zero.

\subsection{Local estimates for derivations}

View $T_F$ as $\Der_k(F,F)$. For an $F$-subspace $P\subset T_F$ write
$[D_1,D_2]=D_1D_2-D_2D_1$. Reduction modulo $P$ makes this expression
$F$-bilinear for $D_1,D_2\in P$.
\begin{lemma}[Brackets and higher derivatives]\label{lem:jet}
The bracket map $P\otimes P\to T_F/P$ is nonexpanding. Let
$g_1,\ldots,g_N$ be the monomials of total degree at most $m$ in
$y_1,\ldots,y_r\in F$. Put
\[
 M_v=\max(1,|y_1|,\ldots,|y_r|).
\]
Let $K_j\subset F^N$ be the coefficient vectors $a$ annihilating
$(D_1\cdots D_l g_i)_i$ for every word of length $l<j$ in $P$,
including the empty word if $j>0$. With the sup norm on $F^N$ the map
\[
 K_j/K_{j+1}\longrightarrow (P^\vee)^{\otimes j},\qquad
 a\longmapsto
 \left[(D_1,\ldots,D_j)\mapsto\sum_i a_i D_1\cdots D_j g_i\right]
\]
is injective of local operator norm at most $M_v^m$. For $j=0$ take the
target to be the scalar field. If $P$ is closed under brackets, its
image consists of symmetric tensors.
\end{lemma}
\begin{proof}
Every derivative falling on a scalar multiplying one of the $D_l$
introduces a shorter word on the $g_i$. Thus the displayed expression
is multilinear on $K_j$, and it factors through the specified quotient
with zero kernel. Interchanging adjacent derivations introduces their
bracket in a shorter word, proving symmetry in the involutive case.
The coefficients $a_i$ are outside the derivatives.

At $c=0$, \eqref{eq:cost} gives $|Df|\le\|D\|\,|f|$ for every $f$.
This proves the bracket estimate by the definition of the dual norm
and proves the jet bound by iteration. The multilinear bound gives the
tensor bound using almost orthogonal bases. This argument includes the
trivial valuation when $c=0$. For a trivial valuation with $c>0$ all
the norms of nonzero vectors defined over the field are one.

At $c>0$ with nontrivial valuation, the distinction between a parameter
and its logarithm matters. Write the completion as $\kappa((\pi))$ as
in \eqref{eq:disc}, and write $g=v(\pi)=ec$ for $e\in\Z_{>0}$.
Extend locally to $\kappa((s))$ by $\pi=s^e$, with $v(s)=c$. This
auxiliary extension is used only to verify a norm estimate. In the
extended cotangent space $\dd s=(s/e)\dlog\pi$ and the $\dd u_i$
form an orthonormal basis by \eqref{eq:disc}. The dual unit ball consists
of combinations of $\partial_s$ and coefficient derivations with
integral coefficients. They preserve $\kappa[[s]]$. Conversely a
derivation in this extended tangent space preserving the valuation
ring is in the unit ball, as is seen by testing $s$ and the $u_i$.
The commutator of two such derivations preserves the ring.
This proves the bracket estimate, since bracket modulo $P$ commutes
with this scalar extension by the Leibniz rule.

For the jet estimate choose $b=1$ or one of the $y_l$ with $|b|=M_v$.
All $b^{-m}g_i$ are integral. Replacing $g_i$ by $b^{-m}g_i$ multiplies
the order $j$ expression on $K_j$ by $b^{-m}$, since all the other
terms vanish by the lower equations. The lower equations remain valid
for words in scalar-extended derivations by expanding in a fixed basis
of $P$ and applying the product rule. Consequently, for unit derivations
the resulting expression is bounded by $\max|a_i|$. Subspaces of the
standard sup norm over this discretely valued extension have orthonormal
bases by pivot elimination. Testing such bases and using the quotient
norm proves the asserted estimate, which descends to the original
space. In particular no factor exponential in the order $j$ is lost.
\end{proof}

\begin{prop}[Constants of a positive distribution]\label{prop:fol}
If $P\subset T_F$ is closed under brackets and $\mumin(P)>0$, let
$C=\{f\in F:Df=0\text{ for all }D\in P\}$. Then
\[
 P=T_{F/C}:=\Der_C(F,F).
\]
\end{prop}
\begin{proof}
Write $p=\dim P$, $r=\trdeg_C F$ and $\alpha=\mumin(P)>0$.
Clearly $p\le r$. Choose a transcendence basis $y_1,\ldots,y_r$ over
$C$ and form the monomials in Lemma~\ref{lem:jet}. They are linearly
independent over $C$ and $N=\binom{m+r}{r}$.

The rows of all word derivatives span $F^N$. Indeed, their row span
is stable under each derivation of $P$. The reduced row echelon basis
of this space has derivative with all pivot entries zero, hence derivative
zero. The basis therefore has coefficients in $C$. If the rank were less
than $N$, taking a nonzero null vector over $C$ and using the empty
word would contradict independence of the monomials. Thus $K_j=0$
eventually for fixed $m$.

Set $r_j=\dim(K_j/K_{j+1})$ and $H=\int\log M_v$. By symmetry,
$r_j\le\binom{p+j-1}{p-1}$. The target in Lemma~\ref{lem:jet} has
maximal slope $-j\alpha$ by \CY. On taking determinants of the graded
injections the source degrees are at most $r_j(mH-j\alpha)$.
Additivity for the filtration of the trivial bundle yields
\[
 0=\sum_j\bdeg(K_j/K_{j+1})
   \le mHN-\alpha\sum_j j r_j,\qquad \sum_j r_j=N .
\]
For $L=1+2H/\alpha$, at least $N/2$ dimensions occur with $j\le Lm$.
Their total is $O_{P,y}(m^p)$. Comparing with $N\asymp m^r$ gives
$r\le p$, which proves equality of the derivation spaces.
\end{proof}

\begin{theorem}[Tangent semipositivity]\label{thm:positive}
For every generic tuple field $F$ of positive transcendence degree
with its profile, $\mumin(T_F)\ge0$. Moreover for every joint extension
$E/F$ from additional tuples, every quotient of $T_F\otimes_F E$
has nonnegative degree.
\end{theorem}
\begin{proof}
If there is a negative slope in the Harder--Narasimhan filtration,
the nonnegativity of $b(F)$ forces a positive slope as well. Take the
nonzero positive part $P$, so $\mumin(P)>0$, $\mumax(T_F/P)\le0$
and $\bdeg(T_F/P)<0$. The bracket of Lemma~\ref{lem:jet} vanishes by
the slope inequality, since $\mumin(P\otimes P)=2\mumin(P)>0$.
Proposition~\ref{prop:fol} identifies $P=T_{F/C}$.
The intermediate field $C$ is finitely generated over $k$. Indeed take
a transcendence basis of $C/k$ and complete it to one of $F/k$. The
relative algebraic closure of the first rational function field inside
$F$ is finite, by linear disjointness from the remaining pure
transcendental extension and finiteness of $F$ over the full rational
function field. Evaluate generators of $C$ on the original sequence.
Lemma~\ref{lem:iso} gives $\bdeg(T_F/P)=b(C)\ge0$ by Lemma~\ref{lem:b},
a contradiction.

Apply this conclusion to $E$ itself. The restriction
$T_E\to T_F\otimes_F E$ is a metric quotient by Lemma~\ref{lem:iso}.
Every further quotient is a quotient of $T_E$, proving the last claim.
No general invariance of semistability under transcendental field
extension is assumed.
\end{proof}

\section{Moving parameters and independent selections}\label{sec:sets}

Throughout, finite tuples range in fixed affine spaces. For $R_i\to\infty$
write $a_i$ for a tuple common to index $i$, and $S_i$ for a finite nonempty
set of distinct tuples $x$. All logarithmic heights are $O(R_i)$ uniformly.
The exponent of the sets is $s$ when $\log |S_i|/R_i\to s$.
A family is \emph{homogeneous} if every choice $x_i\in S_i$ has the same
eventual polynomial zero tests and the same limits \eqref{eq:profiles}
for $(a_i,x_i)$. Put $A_0=k(a)$, $F=k(a,x)$ for the corresponding fields,
and write
\begin{equation}\label{eq:rel}
 n=\trdeg_{A_0}F,\qquad
 U=T_{F/A_0}=\ker(T_F\to T_{A_0}\otimes F),\qquad
 u=\bdeg U=b(F)-b(A_0).
\end{equation}
The letter $A_0$ denotes a field here, distinct from an ample divisor.
When the common tuple is empty $A_0=k$. All selections below may pass to
subsequences of the indices $i$. A full-exponent selection retains
exponent $s$, allowing a factor $\exp(o(R_i))$ in cardinality.

\begin{lemma}[Selection and minimal dimension]\label{lem:selection}
After a full-exponent selection a family can be made homogeneous.
It may moreover be made homogeneous of minimal relative dimension
under further full-exponent selections and adjunction of fixed-length
common tuples of heights $O(R_i)$. For such a family, after a possible
finite algebraic enlargement of its parameter field realized by common
tuples, $F/A_0$ is regular. For every fixed $m\ge1$, from any
full-exponent selection one can choose $m$ tuples at each index whose
joint generic field $G$ has
\[
 \trdeg_{A_0}G=mn.
\]
In this assertion $G$ is generated by the $m$ tuples and the common
parameters. Their marginal profiles are unchanged.
\end{lemma}

\begin{proof}
For the first assertion enumerate the polynomial tests and all the
profile tests on rational expressions over $k$, giving undefined
expressions a separate symbol. For the first $l$ tests use intervals of
width $1/l$ in fixed bounded ranges for the normalized sums. Such ranges
exist from the height bounds, even before choosing a generic locus.
The number of resulting colors is bounded in terms of $l$, independently
of $i$. Let $l$ grow sufficiently slowly that the logarithm of the
color count is $o(R_i)$. Retain a largest color and take a diagonal
subsequence on which each test has a limit. This proves homogeneity.
In particular each assertion about a fixed test is uniform over the
retained sets, since a contrary choice of points would violate the
definition.

The minimum in the second assertion exists by well ordering, and stays
minimal after any further allowed full-exponent choice. The algebraic
closure of $A_0$ in $F$ is finite over $A_0$ by the field argument in
Theorem~\ref{thm:positive}. Evaluate its generators, expressed as rational
functions of $(a,x)$. At fixed $a_i$ they have only boundedly many
possible values by their algebraic equations with nonvanishing leading
coefficients. Fix the most common tuple of values at each $i$ and add it
to the parameters. This preserves the exponent and relative dimension,
and gives a regular extension in characteristic zero.

Here is the interpolation detail for the last assertion. For each fixed
degree $D$ choose from the monomials in $x$ of degree at most $D$ a basis
$f_1,\ldots,f_h$ of their span over $A_0$ in $F$. On every full-exponent
selection their evaluations span rank $h$ over $k$ eventually. Otherwise
there is a relation with coefficients $c_i$ of logarithmic height
$O_D(R_i)$ valid on the entire selected set. Indeed choose a maximal
independent set of rows in the evaluation matrix and use minors to find
a nonzero null vector, normalized with one entry 1. Adjoin $c_i$ as common
parameters, homogenize and write $A'=k(a,c)$ for the new field. If the
relative dimension is still $n$, the natural map
\[
 F\otimes_{A_0} A'\longrightarrow FA'
\]
is injective. To see this, use a finitely generated $A_0$-algebra model
of $F$ with fraction field $F$. Its scalar extension is integral by
regularity and has dimension $n$ over $A'$. A nonzero prime kernel
lowers that dimension. Localizing gives the assertion. The relation
$\sum c_j f_j=0$ contradicts this injection. A dimension drop contradicts
minimality. Thus full evaluation rank holds.

The product of $m$ copies of a geometrically integral model over $A_0$
is integral. Tensor the preceding evaluation matrices. Any nonzero
polynomial restriction to this generic product is detected eventually
by some sampled $m$-tuple. Indeed expand in the tensor basis with
coefficients in $A_0$. A fixed nonzero coefficient remains nonzero on
the parameters, and the finitely many basis identities specialize
uniformly on the sets. Apply this to products of finite lists of nonzero
restrictions and diagonalize. Identities on the generic product hold by
the same basis expansions. This gives the required joint field and
one may extract its profile.
\end{proof}

A homogeneous family as in the last assertion, with minimal relative
dimension and regular extension, will be called \emph{minimal} below.
If $s>0$, then $n>0$ since finitely many algebraic coordinates admit
only boundedly many specializations over fixed parameters.

\begin{lemma}[Many copies over a common parameter]\label{lem:many}
In a minimal family $u\ge0$. Suppose on a full-exponent selection we
attach to each point an auxiliary tuple of logarithmic height $O(R_i)$,
possibly depending on that point. Assume that the enlarged tuples are
homogeneous, with field $E\supset F$. If $S\subset U\otimes_F E$ is a
subspace defined by these data, then
\begin{equation}\label{eq:cap}
 \lambda(S)\le u .
\end{equation}
\end{lemma}
\begin{proof}
Take $m$ copies as in Lemma~\ref{lem:selection} and then also extract
the joint profile with all their auxiliary tuples. Denote the latter
field by $J$ and the field without the auxiliaries by $G$. Work over $J$.
Use the subscript $\nu$ for the copies of $U$ and $S$. The restriction
map
\[
 T_{G/A_0}\otimes_G J\longrightarrow
 \bigoplus_{\nu=1}^{m}U_\nu
\]
is nonexpanding with the sup norm, since each restriction has that
property. It is an algebraic isomorphism by generation and the dimension
$mn$. Compose it with the quotient onto
$Q=\bigoplus_\nu U_\nu/S_\nu$ and let $K$ be the kernel of this composite.
It is important that we only use the map in its nonexpanding direction.

The space $K$ is a subspace of $T_G\otimes_G J$. Theorem~\ref{thm:positive}
applied to the quotient by $K$ gives $\bdeg K\le b(G)$. Consequently the
induced bijective contraction to $Q$ gives
\begin{align*}
 m(u-\lambda(S))=\bdeg Q
   &\ge \bdeg(T_{G/A_0}\otimes_G J)-\bdeg K\\
   &\ge b(G)-b(A_0)-b(G)=-b(A_0).
\end{align*}
The first equality uses the identical marginal profiles. This holds
for every fixed $m$. Letting $m$ increase proves \eqref{eq:cap}.
Taking the zero subspace proves $u\ge0$.
\end{proof}

\subsection{Uniformity for a later choice of subspace}

The previous lemma concerns full-exponent selections. A congruence class
can have exponentially smaller size. We need a conclusion valid on it
even if the subspace depends on the class.

\begin{prop}[Uniform subspace bound]\label{prop:uniform}
A minimal family has a full-exponent subfamily with the following
property. For any sequence of points of that subfamily, along any
subsequence, adjoin any bounded number of coordinates of logarithmic
height $O(R_i)$ and take a joint generic profile $E$. Then every
$E$-subspace $S\subset U\otimes_F E$ satisfies $\lambda(S)\le u$.
The new coordinates can be chosen after the subfamily.
\end{prop}
\begin{proof}
Choose a basis of $T_F$ adapted to $U$ and use this basis to represent
the latter by $n$ coordinates. The basis and the pairings with any fixed
list of $\dlog f$ are rational functions of $(a,x)$, defined uniformly
for large $i$. For an actual $k$-subspace $P\subset k^n$ of dimension
$d>0$ use its reduced echelon basis. Define its score
$\sigma_{i,l}(x,P)$ by evaluating the right side of \eqref{eq:project}
with the $l$th list at the actual $(a_i,x,P)$, replacing $v,c$ by
$a_w,c_w$ and the integral by $R_i^{-1}\sum_w$. Omit zero minors. The
list spans the full cotangent space on specialization for large $i$,
so some minor survives for every $P$. This definition is a numerical
test, with no claim about a finite-stage norm at the Archimedean places.
Along a homogeneous sequence of the enlarged tuples, the score tends
to $\lambda_l(S)$ for the corresponding subspace, since the minor
zero patterns stabilize and the formula is a profile test.

Fix positive integers $C,l$, a dimension $d$ and rational $\eta>0$.
Call a point bad for these data if it admits $P$ with echelon coordinates
of log height at most $CR_i$ and
\[
 \sigma_{i,l}(x,P)> u+b_l(F)-b(F)+\eta .
\]
The bad sets have upper exponent strictly below $s$, where the empty set
has exponent $-\infty$. If their upper exponent were $s$, take a
subsequence realizing it, choose one witness for each point and
homogenize the enlarged tuples with the same exponent. Then
Lemma~\ref{lem:many} and \eqref{eq:tail} would imply
$\lambda_l(S)\le u+b_l(F)-b(F)$, a contradiction.

For any finite list of these tests the union of bad sets is negligible.
Take a slowly increasing list exhausting all tests and discard its union,
keeping, for example, at least half the points. Given a later $E$ and $S$,
evaluate its echelon coordinates on the chosen enlarged sequence. They
are rational functions of the fixed tuple and hence satisfy some
integer bound $C$ as above. For each fixed $l$ and $\eta$ pass to the
limit in the good inequality. First let $\eta$ go to zero, then use
\eqref{eq:tail} as $l$ goes to infinity. This proves the assertion.
The zero subspace is covered by $u\ge0$.
\end{proof}

\section{One congruence at a time}\label{sec:descent}

\begin{prop}[A descent step]\label{prop:step}
Let a minimal family have exponent $s>0$, relative dimension $n$ and
relative degree $u$ as in \eqref{eq:rel}. For any fixed $t>0$ with $nt<s$
one can pass to a minimal family with additional common parameters and
invariants $s',n',u'$ satisfying
\begin{equation}\label{eq:step}
 s'\ge s-nt,\qquad 1\le n'\le n,\qquad 0\le u'\le u-n't .
\end{equation}
\end{prop}
\begin{proof}
First use Proposition~\ref{prop:uniform}. Choose a relative transcendence
basis $q_1,\ldots,q_n$ in $F$ over $A_0$, for instance from the coordinates
of $x$. Pick a prime ideal $\pp_i$ of logarithmic norm $o(R_i)$ such that
a proportion $1-o(1)$ of the points are units at this prime for every
function in a slowly growing initial list exhausting $F^\times$ and
including the $q_j$. In detail take one prime ideal above each rational
prime in $[R_i^4,2R_i^4]$. There are more than $R_i^3$ choices for large
$i$. A fixed nonzero rational function has at most $O(R_i)$ prime
divisors of its numerator and denominator uniformly on the points, by
the height bound. Choose the list slowly enough that all evaluations
are defined and nonzero and the total number of excluded primes per
point is $o(R_i^3)$. Average over the primes and keep the good points.
All fixed functions of the old tuple will eventually be units there.

Take an integer $e_i$ with $e_i\log\N\pp_i=tR_i+o(R_i)$, by rounding.
The integral residues of $(q_1,\ldots,q_n)$ modulo $\pp_i^{e_i}$ have at
most $\exp(ntR_i+o(R_i))$ possibilities. Keep one largest class,
pass to a subsequence on which its exponent $s'\ge s-nt$ exists, and
choose a representative $y_i$ in that class. Attach $y_i$ to the common
parameters. Apply Lemma~\ref{lem:selection} to this class, with arbitrary
further common parameters permitted and keeping exponent $s'$. The
representative remains fixed even if it is subsequently discarded from
the point set. Denote the new common field by $A_1\supset A_0$, the new
tuple field by $F'=A_1F$ and the new vertical tangent by $U'=T_{F'/A_1}$.
The old profile persists by homogeneity. We have $1\le n'\le n$, and
$u'\ge0$ by Lemma~\ref{lem:many}.

Restriction maps $U'$ injectively and nonexpansively to
$U\otimes_F F'$, since $F'=A_1F$. Denote its image, with the target
subspace norm, by $S$. Proposition~\ref{prop:uniform} gives
$\lambda(S)\le u$ even though the retained class can have smaller
exponent. We now quantify the contraction at the selected prime.

Write $c_j=q_j(a,y)\in A_1$ for the values at the representative, viewing
$q_j$ as a rational expression in the old tuple. For each nonzero
$f_j=q_j-c_j$ we have
\[
 a_{\pp_i}(f_j)\ge tR_i+o(R_i).
\]
Some $f_j$ is nonzero, since otherwise the new relative dimension
would vanish. Split off the marked mass of Lemma~\ref{lem:real} for
the new field, with weight $w>0$ and valuation $v_*$. At this mass
$c=0$, $v_*|_F$ is trivial, and $w\,v_*(f_j)\ge t$ for every nonzero
$f_j$. No triviality on the new common field is required.

The $\dd q_j$ form an orthonormal basis of $U^\vee$ at this mass,
because the old valuation is trivial. On $S^\vee$ their images give
a quotient of this sup norm. Some $n'$ of them have wedge of norm one,
by the maximal minor formula, or by pivot elimination. Their images
in $(U')^\vee$ are the classes of $\dd f_j$, since the $\dd c_j$ vanish
on $U'$. For these indices $f_j\ne0$, and each new norm is at most
$\exp(-v_*(f_j))$ by \eqref{eq:cost}. Thus the dual determinant loses
at least $n't$ in integrated log norm at the marked mass. At every
other place the map is nonexpanding. With the cotangent sign convention,
\[
 u'=\bdeg U'\le \lambda(S)-n't\le u-n't .
\]
This proves \eqref{eq:step}.
\end{proof}

\begin{theorem}[Exponent bound for a profile]\label{thm:profile}
Every minimal family satisfies $s\le u$. For an arbitrary homogeneous
family of distinct tuples $x$ without common parameters, one has
\[
 s\le b(k(x)).
\]
\end{theorem}
\begin{proof}
Suppose $s_0-u_0=\delta>0$ for a minimal family of relative dimension
$n_0$. Choose $t=\delta/(3n_0)$. At each step we have
\[
 s_{j+1}-u_{j+1}\ \ge\
 s_j-u_j-(n_j-n_{j+1})t .
\]
The sum of the losses is at most $n_0t$, since the dimensions are
nonincreasing. Thus $s_j\ge s_j-u_j\ge 2\delta/3>n_jt$ as long as
the construction has run, and another step is possible. But $u_j$
is nonnegative and decreases by at least $t$ at each step. After
$\lfloor u_0/t\rfloor+1$ steps we have a contradiction. There are
only finitely many nested extractions.

For the last assertion minimize the relative dimension by adding common
parameters and retaining the same exponent. The relative tangent of the
resulting field injects nonexpansively into the scalar extension of
$T_{k(x)}$. The latter has nonnegative degree on every quotient by
Theorem~\ref{thm:positive}. Thus the degree of the image with the
induced norm is at most $b(k(x))$. This bounds $u$ from above, and
the minimal-family result proves the assertion.
\end{proof}

\section{A logarithmic upper estimate for the differential degree}
\label{sec:log}

To handle the full expression $\Delta_D$ we need an upper estimate
which counts just one prime at the intersection of several components.

\begin{lemma}\label{lem:log}
Let $x_i$ be generic on the smooth pair $(X,D)$ with $h_A(x_i)=O(R_i)$
and with a fixed profile on $F=k(X)$. Then
\[
 b(F)\le\liminf_i \frac{N_D^{(1)}(x_i)-h_{K_X+D}(x_i)}{R_i}.
\]
\end{lemma}
\begin{proof}
For $D=\varnothing$ this is Lemma~\ref{lem:b}. Use a finite cover
with local equations $t_1,\dots,t_r$ for components of $D$ and ordinary
functions $g_{r+1},\dots,g_n$ such that
\[
 \theta=\dlog t_1\wedge\cdots\wedge\dlog t_r
        \wedge\dd g_{r+1}\wedge\cdots\wedge\dd g_n
\]
is a frame of $K_X+D$. Such charts exist for a simple normal crossings
divisor over $k$ with smooth components, by extending the indicated
independent differentials and shrinking. We use this convention for
simple normal crossings. Away from the boundary take ordinary frames.
All charts and functions are fixed and extend at good primes.
Write $\omega=h\theta$ in each chart.

Fix an integer $M\ge1$. In the finite generating list include all
functions above, and in each chart every needed ratio
$t_j^{a}/t_l^{b}$ for $1\le a,b\le M$ and $j\ne l$. At an actual good
prime choose a chart at the reduction and put $m_j=\ord_\pp t_j(x_i)$.
The columns for $\dd g_j$ cost at most zero by regularity, using
$\dd g_j=g_j\dlog g_j$. A logarithmic column with $m_j=0$ costs zero.
If $0<\max m_j\le M$, take an index $l$ with $m_l>0$, retain $\dlog t_l$,
and replace each other column of positive order by
\[
 \dlog(t_j^{m_l}/t_l^{m_j})=
 m_l\,\dlog t_j-m_j\,\dlog t_l.
\]
These new columns have cost zero, and the determinant factor is a power
of $m_l$, a unit away from primes of residue characteristic at most $M$.
The remaining cost is exactly one contact allowance. If instead some
$m_j>M$, use the original columns with at most $n$ such allowances.

Thus, away from a fixed finite set depending on $M$, the local
finite-list test \eqref{eq:det} is bounded above by the ordinary
log norm of $\omega(x_i)$ in $K_X+D$, plus the truncated cost and at
most
\[
 \frac{n}{M}\left(\sum_j m_j\right)\log\N\pp .
\]
At the finitely many excluded places use compact subcharts and the
original columns, with $O_M(1)$ total error. At infinity the cost of
each logarithmic generator in the test is zero. The sum of the
nontruncated local orders times $\log\N\pp$ is $O(R_i)$ with a constant
independent of $M$, by the height bound for $D$ and effectivity.
The finite-list integral therefore bounds $b(F)$ from above by the
claimed lower limit plus $O(1/M)$. Let $M\to\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:count}]
Dimension zero is immediate. Suppose \eqref{eq:count} fails for a
fixed $\epsilon>0$. Enlarge the excluded set initially by that of
\Voj\ at $\eta=\epsilon/4$ and by the complement of a fixed affine chart.
Enumerate the proper closed subsets defined over $k$, and successively
exclude finite unions of them. For the $i$th choice take $R_i,u_i$
with the ratio of the count to $\exp(u_i+\epsilon R_i)$ tending to
infinity. Bounded $R_i$ cannot cause this, by Northcott finiteness
and the minimum of $\Delta_D$ on a finite nonempty set. Pass to
$R_i\to\infty$. A nonempty set gives $u_i\ge-\epsilon R_i/4-O(1)$
by \Voj. An ambient projective embedding bounds the total count by
$\exp(O(R_i))$, so we may take $u_i/R_i\to a$ finite and the exponents
of the sets tending to $s\ge a+\epsilon>0$.

These sets escape every fixed proper closed subset. Affine coordinate
heights are $O(R_i)$ by ampleness. Homogenize with the same exponent.
The field is $k(X)$, so Theorem~\ref{thm:profile} and
Lemma~\ref{lem:log} imply $s\le b(k(X))\le a$, a contradiction.
\end{proof}

\begin{cor}[Equivalent weighted form]\label{cor:weighted}
With the same inputs, for every $\epsilon>0$ off a proper closed set
depending on $\epsilon$ one has
\begin{equation}\label{eq:weighted}
 \sum_{\substack{x\in (X\setminus Z_\epsilon)(k)\\h_A(x)\le R}}
       \exp\!\big(h_{K_X+D}(x)-N_D^{(1)}(x)\big)
       \ll_\epsilon \exp(\epsilon R).
\end{equation}
Conversely, \eqref{eq:weighted} implies \eqref{eq:count}, and
\eqref{eq:count} for a single pair implies \Voj\ for that pair.
\end{cor}
\begin{proof}
Both heights and the truncated count are $O(1+R)$ in absolute value,
using the full contact height for the latter. Sum \eqref{eq:count}
with $\epsilon/2$ in unit intervals of $\Delta_D$. Each interval
contributes $O(\exp(\epsilon R/2))$ and there are $O(1+R)$ intervals.
Conversely each point in \eqref{eq:count} has weight at least $e^{-u}$.
Finally set $R=\max(1,h_A(x))$ and $u=\Delta_D(x)$ and use that a
nonempty set has size at least one.
\end{proof}

Thus, with the slope input available, the two assertions for
\emph{all} smooth projective pairs are equivalent to truncated Vojta
for all such pairs. The forward proof uses products and auxiliary
models of higher dimension even for an initial variety of small dimension.

\section{An open set independent of the error exponent}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use the geometric theorem of Lehmann--Tanimoto
\cite[Theorem 3.3]{LTrat}, based on boundedness and the work including
Hacon--Jiang \cite{HJ}. The union of geometric subvarieties of strictly
larger $a$-invariant is contained in a proper closed subset. Take the
Zariski closure of the union, which is Galois invariant. Also exclude the
support of the effective part of a decomposition $L\sim_\Q A_1+E$ with
$A_1$ ample and $E$ effective. Such a decomposition can be taken over $k$
by bigness. Call the resulting open $U$. On $U$, the height of a fixed
ambient projective embedding is $O(1+\max(0,h_L))$ and the restriction
of $L$ to any positive-dimensional subvariety meeting $U$ is big.

If the proposed bound fails, take $R_i=\log B_i\to\infty$ and homogenize
a family of exponent $s>a(X,L)$, after restricting to one affine chart
of a finite cover. The resulting generic locus has projective closure
$Y$ meeting $U$. It has positive dimension, is geometrically integral,
and $a(Y,L|_Y)\le a(X,L)$. For non-uniruled $Y$ use the nonnegative
threshold convention. Lift to a smooth projective resolution
$\nu:\widetilde Y\to Y$ over the open where it is an isomorphism.
The lifted sequence is generic, of height $O(R_i)$, and has the same
function field with its profile. For each rational $q>a(X,L)$ the divisor
$K_{\widetilde Y}+q\nu^*L$ is big. A fixed effective multiple gives
a height lower bound off a proper closed set. Hence
\[
 s\le b(k(Y))\le\liminf_i
       h_{-K_{\widetilde Y}}(\widetilde x_i)/R_i \le q .
\]
Here we used Theorem~\ref{thm:profile}, Lemma~\ref{lem:b}, and
$h_L(x_i)\le R_i$. Let $q$ decrease to $a(X,L)$. For $L=-K_X$
ample, $a(X,L)=1$ and the effective part $E$ may be taken zero.
\end{proof}

\paragraph{What the open set does.}
On a smooth del Pezzo surface only geometrically rational curves of
anticanonical degree one have larger $a$. On a smooth cubic surface
these are the geometric lines. In degree one the exclusion includes
singular rational anticanonical members as well as the $(-1)$-curves.
For a cubic surface containing two skew lines over $k$, the lower bound
of Frei--Sofos \cite[Theorem 1.2]{FS} on the complement of the lines
would give
\[
 B(\log B)^{\rho(X/k)-1}\ll N(U,B)\ll_\epsilon B^{1+\epsilon},
 \qquad \lim_{B\to\infty}\frac{\log N(U,B)}{\log B}=1 .
\]
An asymptotic formula in general can require excluding a thin set which
is Zariski dense \cite{LT}. This is compatible with the fixed closed
exceptional set for the weaker exponent bound.

\section{A separate test on curves and on \texorpdfstring{$abc$}{abc} triples}
\label{sec:abc}

Here is a shorter argument for the curve case of the weighted conclusion.
It uses \Voj\ alone and can be read independently of the slope argument.

\begin{prop}[Curve estimate from the small diagonal]\label{prop:curve}
Let $C$ be a smooth projective geometrically integral curve, $D$ a reduced
divisor and $A$ ample. Under \Voj\ on auxiliary varieties of arbitrary
fixed dimension,
\begin{equation}\label{eq:curve}
 \sum_{\substack{x\in(C\setminus D)(k)\\ h_A(x)\le R}}
          e^{-\Delta_D(x)}\ll_{\epsilon,C,A,D,k}e^{\epsilon R}.
\end{equation}
Here the finite exceptional set can be restored.
\end{prop}
\begin{proof}
It suffices to bound the count with $\Delta_D\le u$ by
$O_\epsilon(e^{u+\epsilon R})$ uniformly in $u$. On a curve \Voj\ gives
$u\ge-\epsilon R/4-O_\epsilon(1)$ for a nonempty count, absorbing the
finitely many exceptions. Also $\Delta_D=O(1+R)$. If the bound fails,
take a sequence $R\to\infty$ with $u/R\to a$ finite and exponent
$s\ge a+\epsilon>0$. Choose $\max(0,a)<t<s$ and an integer $m\ge3$
with $(m-2)t>ma$.

Average over primes of logarithmic norm $o(R)$ as in the proof of
Proposition~\ref{prop:step}. Keep at least half the points with good
reduction outside $D$ at one such prime. Indeed the number of contact
primes for each point is $O(1+R)$. Take a power of this prime of log
norm $tR+o(R)$. There are $O(\exp(tR+o(R)))$ residue classes on the
curve. Over the residue field a fixed finite map to $\PP^1$ gives the
linear bound, and smoothness gives the lifting bound. Thus one class
contains a number of points tending to infinity.

Let $\pi:Y\to C^m$ blow up the small diagonal and then resolve the
total boundary, making no further changes over $(C\setminus D)^m$.
Write $D_m=\sum_j\operatorname{pr}_j^*D$ and $D'$ for the reduced
inverse image of $D_m$. The divisor
\[
 E_{\log}=K_Y+D'-\pi^*(K_{C^m}+D_m)
\]
with compatible canonical representatives is effective. Indeed the
pullback of a local log volume form has at worst logarithmic poles
along $D'$ by writing each boundary equation as a unit times a monomial.
Away from $D_m$, $E_{\log}$ is $(m-2)$ times the exceptional divisor
of the diagonal blow-up, since the diagonal has codimension $m-1$.

For any tuple in the chosen class off the diagonal, its lift satisfies
$h_{E_{\log}}\ge (m-2)tR+o(R)$, using the diagonal ideal at the chosen
prime and effectivity elsewhere. At good primes a contact with $D'$
requires a contact in some coordinate. Thus
\[
 h_{K_Y+D'}-N_{D'}^{(1)}
      \ge (m-2)tR-mu+o(R)
\]
at such lifts. Any fixed ample height on $Y$ is $O_m(R)$ on this
isomorphism locus by the height bound for a fixed rational map.
Take the coefficient in \Voj\ sufficiently small. Every such tuple
then maps into a fixed proper closed subset of $C^m$, including the
diagonal. This is impossible for the full $m$-fold power of a set
whose size tends to infinity. A nonzero multihomogeneous equation on
$C^m$ vanishing on that proper subset has fixed separate degrees.
On the curve a set larger than the degree of a given line bundle
detects every nonzero section of that bundle. Tensor the evaluation
maps. This contradiction proves the uniform count, and summing in
unit intervals as in Corollary~\ref{cor:weighted} gives \eqref{eq:curve}.
\end{proof}

\begin{cor}[A weighted radical sum and the exponent of a counting function]
\label{cor:abc}
For positive coprime $a,b$ put $c=a+b$, and let $\operatorname{rad}(n)$
be the product of distinct prime divisors of $n$. Under the same input
as Proposition~\ref{prop:curve},
\begin{equation}\label{eq:abc}
 \sum_{\substack{a,b\ge1,\ (a,b)=1\\ c=a+b\le X}}
       \frac{c}{\operatorname{rad}(abc)}
       \ll_\epsilon X^\epsilon .
\end{equation}
For the counting function of \cite{BBLT}, with ordered summands, define
\[
 N_\lambda(X)=\#\{a,b\ge1:(a,b)=1,\ c=a+b\le X,\
                         \operatorname{rad}(abc)<c^\lambda\}.
\]
For every fixed $1\le\lambda\le3$ the proposed consequence is
$N_\lambda(X)=X^{\lambda-1+o(1)}$.
\end{cor}
\begin{proof}
Take $x=a/c$ on $\PP^1$ over $\Q$ and $D=\{0,1,\infty\}$.
With the usual metrics $h_{K+D}=\log c+O(1)$ and
$N_D^{(1)}=\log\operatorname{rad}(abc)+O(1)$. This gives
\eqref{eq:abc}. Each counted summand has weight at least
$X^{1-\lambda}$ when $\lambda\ge1$, proving the upper exponent.

At $\lambda=1$, $(1,8,9)$ gives a positive lower bound. In fact the
triples $(1,2^{6j}-1,2^{6j})$ work for every $j\ge1$, as the middle
term is divisible by $9$. For $1<\lambda\le3$ take any
$0<\beta<(\lambda-1)/2$. Put
\[
 m=\lfloor1/\beta\rfloor,\qquad v=1-m\beta,\qquad
 u=(m+1)\beta-1 .
\]
Then $u>0$, $v\ge0$, $u+v=\beta$ and $mu+(m+1)v=1$.
Form $a=p^m q^{m+1}$ and $b=r^m s^{m+1}$ from distinct primes,
with $p,r$ in $[X^u/8,X^u/4]$ and $q,s$ in $[X^v/8,X^v/4]$.
Omit $q,s$ when $v=0$. For large $X$ this gives $c\asymp_\beta X$,
$c\le X$ and $\operatorname{rad}(abc)\ll X^{1+2\beta}<c^\lambda$.
By the prime number theorem and unique factorization there are
$X^{2\beta+o(1)}$ distinct ordered pairs. Let $\beta$ increase to
$(\lambda-1)/2$ after taking the lower limit of logarithmic exponents.
\end{proof}

The weighted sum is a consequence of the full higher-dimensional
height input. Controlling the terms individually leaves the number of terms to be estimated.

\begin{cor}[Mazur's separate radical conditions in Kane's formulation]
\label{cor:mazur}
Let $0<\alpha,\beta,\gamma\le1$ and $\sigma=\alpha+\beta+\gamma>1$.
Count nonzero primitive signed integer triples $A+B+C=0$ with maximum
absolute value at most $X$ and
\[
 \operatorname{rad}(|A|)\le |A|^\alpha,\qquad
 \operatorname{rad}(|B|)\le |B|^\beta,\qquad
 \operatorname{rad}(|C|)\le |C|^\gamma .
\]
Under \Voj\ the proposed consequence is
$S_{\alpha,\beta,\gamma}(X)=X^{\sigma-1+o(1)}$.
\end{cor}
\begin{proof}
Change signs simultaneously if needed and permute the entries to obtain
$a+b=c$ in positive integers, with bounded multiplicity. Then
$\operatorname{rad}(abc)\le c^\sigma$, so each weight in
\eqref{eq:abc} is at least $X^{1-\sigma}$. The upper bound follows.
For the lower bound use Kane \cite[Conjecture 2 and Theorem 1]{Kane},
which gives $\gg X^{\sigma-1}/(\log X)^2$. The individual thresholds
in this corollary are powers of the entries themselves. Replacing all
three bases by $X$ would invalidate the weight comparison at small $c$.
\end{proof}

\clearpage
\section{The logarithmic factor and the scope of the argument}

Let $\rho=\rk\operatorname{Pic}(X)$ over $k$ for a smooth Fano variety.
Use bounded lattice boxes for the vector of logarithmic heights in
the dual Picard space. Suppose the retained vectors are within bounded
distance of the dual effective cone and write
$\ell(v)=\langle -K_X,v\rangle$. The functional is strictly positive
on the nonzero cone. Thus the number of boxes in a shell
$j\le\ell(v)<j+1$ is $O((1+j)^{\rho-1})$ by thickening a bounded-width
slab of radius $O(1+j)$. If $M_v$ denotes the count in a box, it
would suffice for the sharp upper order to prove
\[
 \sum_{j\le\ell(v)<j+1} e^{-\ell(v)}M_v\ll(1+j)^{\rho-1}.
\]
Summing after multiplication by $e^j$ would give the predicted
$O(B(1+\log B)^{\rho-1})$. See \cite{Peyre,Bong} for multi-height
methods. Our construction gives only exponential-rate control, even
on one box. The choice of $t$ uses a fixed gap and all the extractions
are qualitative. One cannot let $\epsilon$ depend on $B$ in
Theorem~\ref{thm:main}.

For a check on the normalization, take $\PP^1\times\PP^1$ over $\Q$
with the product of squared sup heights. Each factor has count
$4\sum_{m\le\sqrt{T}}\varphi(m)=(12/\pi^2)T+O(\sqrt{T}\log(2T))$ by
primitive pair counting. Partial summation gives the product count
$(12/\pi^2)^2 B\log B+O(B)$. Both the factor density and the single
free height variable inside a shell are used here.

In the binary normalization of \cite{ATG,ABC}, a shared label $D_S(m)$
on sites of width $w>0$ gives $H_{\rm ten}(D_S(m))=w\log_2 m$. The
direct-sum and scalar rules give, for any finite family of nonempty
boxes and nonzero scalars,
\[
 2^{H_{\rm ten}(\bigoplus_v a_vD_S(M_v))/w}=\sum_v M_v .
\]
The identity is insensitive to the scalars $a_v$. Arithmetic information
for the weighted sum must enter through additional estimates such as
local norms. The tensor slope theorem used for the jets is a separate
input. This paper gives no asymptotic constant or logarithmic saving
at the critical exponent.

\paragraph{A test of the order of the quantifiers.}
If $n=3$ and the chosen class has new relative dimension $n'=1$,
the class selection may cost $3t$ in the exponent, while the guaranteed
drop of relative degree is only $t$. The difference $2t$ can occur
only once on such a path. In a later step of relative dimension one
the loss in the difference is zero. This explains both the dimension
term in \eqref{eq:step} and the need to bound the image subspace
before choosing the class. A bound averaged over all original
points could fail on the selected class.

\paragraph{A different behavior with boundary.}
The weighted sum in \eqref{eq:abc} cannot in general be bounded by a
fixed power of $\log X$. The companion note \emph{Counting $abc$ triples
from truncated Vojta}, Theorem 4.1 and Corollary 4.2, gives an elementary
construction with lower bound
$\exp(c\sqrt{\log X/\log\log X})$ for a fixed $c>0$. None of the proofs
in this paper uses the companion note. This example concerns the
logarithmic pair on $\PP^1$. The ordinary Fano count in the main
question has empty boundary, so the example gives no obstruction to
its predicted power of $\log B$.

\paragraph{Logical dependence.}
The proof of Theorem~\ref{thm:main} needs the empty-boundary upper bound
of Lemma~\ref{lem:b}, together with Theorem~\ref{thm:profile} and the
geometric exceptional set theorem. It still uses truncated \Voj\ at the
lower-bound stage of Lemma~\ref{lem:b}, since divisors appear on
auxiliary models. The proof of Theorem~\ref{thm:count} additionally
needs Lemma~\ref{lem:log}. The argument in Section~\ref{sec:abc} uses
the product case of \Voj\ and elementary counting in residue classes
without appealing to Theorem~\ref{thm:positive}.

\end{document}